\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm]{geometry}
\usepackage{amsmath,amssymb,xcolor}
\usepackage[hidelinks,pdftitle={Counting homotopy types by allowing interference},pdfauthor={Tae Coshida}]{hyperref}
\definecolor{ink}{HTML}{095B60}
\newcommand{\hd}[1]{\par\smallskip{\color{ink}\bfseries #1}\enspace}
\newcommand{\barline}[2]{{\color{ink}\small\sffamily #1\hfill #2\par}\hrule\medskip}
\newcommand{\Z}{\mathbb Z}
\newcommand{\V}{v}
\newcommand{\W}{w}
\begin{document}
\setlength{\emergencystretch}{1.5em}
\linespread{1.01}\selectfont
\setlength\abovedisplayskip{5pt}\setlength\belowdisplayskip{5pt}
\barline{TAE COSHIDA}{SHORT NOTE \quad 1 / 2}
{\LARGE\bfseries Counting homotopy types by allowing interference\par}
\textit{Abstract.} We encode a binary word in the order of a cyclic homology group. Two growth rates preserve the first differing bit even when every earlier layer contributes to a link. This gives a short proof of the asymptotic order in [1, Theorem 1.1].

\hd{Theorem.} Let $h(n)$ count homotopy types of geometric realizations of abstract simplicial complexes on exactly $n$ vertices. Write $B_m=\binom m{\lfloor m/2\rfloor}$. Then $\log_2 h(n)=\Theta(B_n)$. More precisely, for $n\ge46$,
\[
 2^{-43}B_n\le B_{n-42}-1\le\log_2 h(n)\le(1+o(1))B_n.
\]
The upper bound follows by counting antichains of maximal faces [2]. The first inequality follows from $B_{j+1}\le2B_j$. We construct $2^{B_{n-42}-1}$ complexes with distinct homology orders in one degree.

\hd{Why counting is easier.} The construction in [1, Sects.~2--7] uses eight colors to isolate successive steps and can prescribe a finite abelian group. We keep the homology presentation and local arithmetic but require only distinct orders. This permits a triangular incidence pattern, at the cost of a weaker numerical bound. The key is to let the effect of a bit grow faster than the scale at which subsequent bits enter.

\hd{1. A presentation.} Order the vertices as an apex, 40 auxiliary vertices numbered $0,\ldots,39$, then $m+1$ base vertices, where $m=n-42$. Put $r=\lfloor m/2\rfloor$, $k=r+2$ and $L=B_m-1$. Start with the full $(k-1)$-skeleton. Away from the apex, give each increasing $k$-set an integer label $C$. Add the cones over all zero-labelled sets. Add every non-apex $(k+1)$-set whose oriented boundary has label sum zero, and one final simplex specified below.

Then $H_{k-1}(-\,;\Z)$ has the nonzero-labelled sets as generators and the non-apex added boundaries as relations, omitting zero-labelled terms. Indeed, projection off the apex identifies cycles with arbitrary chains there, with inverse $z\mapsto\partial(\mathrm{apex}*z)$. A cycle supported through the apex vanishes by inspection of opposite faces. The added cones kill precisely the discarded coordinates.

\hd{2. The layers.} On the base take pairs $E_i\subset F_i$ of sizes $r,r+1$ for $0\le i\le L$, with $E_i\subset F_{i+1}$ for $i<L$ and $E_j\not\subset F_i$ for $j>i$. In particular the $E_i$ are distinct. For any $0\le r\le m$ this follows by Pascal induction. At $r=0,m$ take one pair. Otherwise concatenate the lists for $(m-1,r)$ and $(m-1,r-1)$, relabelling the second so its first larger set equals the last smaller set of the first. Adjoin the new vertex to both sets of each second-list pair. This gives the bridge and excludes every later cross incidence. Pascal's identity gives $\binom mr$ pairs.

\hd{3. Arithmetic on edges.} Write $pq$ for a directed auxiliary edge, with reversal negating its value. A triangle enforces $pq+qu=pu$. To add $pq$ and $ab$ (equal or disjoint) into a fresh register $cd$, use private vertices $u,v$ and the six triangles on the vertices of the equations
\[
 cq=pq,\quad cu=cq,\quad ad=ab,\quad vd=ad,\quad ud=vd,\quad cd=cu+ud.
\]
Each missing side has value zero. To copy, use $cq=pq$, $cd=cq$. Each equation determines one new edge with coefficient $\pm1$.

Use disjoint directed registers $(2j,2j+1)$ for $0\le j\le10$. In even layers registers $0,1$ are inputs $y,x$ and $2,3$ are outputs. Swap the pairs in odd layers. Double $y$ three times via $4,5$ to its output and $x$ through $6,7,8,9,10$. For $b=0$ copy register 10 to the second output. For $b=1$ put the sum of register 10 and $y$ in that output. The outputs are $(8y,32x+by)$. Use successive private pairs from $22,\ldots,39$. For the input edges $pq,ah$ carrying $y,x$, also set $ph=pq$ by triangle $pqh$. All unassigned edges are zero. No omitted side is assigned elsewhere. Indeed private vertices occur in one addition only, and each pair of registers used together occurs in just one operation, with distinct omitted and assigned sides.

\newpage
\barline{COUNTING HOMOTOPY TYPES BY ALLOWING INTERFERENCE}{2 / 2}
\hd{4. Linking the layers.} Fix bits $b_0,\ldots,b_{L-1}$ and put $b_L=0$. In layer $i$ label $E_i$ joined to each edge by its value for inputs $\V_i=(y_i,x_i)$, multiplied by a common sign $\sigma_i$. Set all other labels to zero. Start with $\V_0=(1,1)$ and $\sigma_0=1$. Write $\W_i=(8y_i,32x_i+b_i y_i)$.

For $t<L$ require zero boundary sum on $F_{t+1}$ joined to each of the two input edges of layer $t+1$. Only deletions from $F_{t+1}$ contribute, with identical signs for both edges. They see the current inputs, the preceding outputs and possibly earlier layers. Choose $\sigma_{t+1}$ so the current and preceding coefficients after including layer signs are opposite. Solving gives
\[
 \V_{t+1}=\W_t+\sum_{j<t}\epsilon_{tj}z_{tj},\qquad
 \epsilon_{tj}\in\{0,\pm1\},\qquad z_{tj}\in\{\V_j,\W_j\}.
\]
Here $\epsilon_{tj}=0$ if $E_j\not\subset F_{t+1}$. Otherwise the two physical edges carry inputs when $j$ and $t+1$ have the same parity and outputs when their parities differ. Thus all signs and choices are independent of the word. In particular $\V_1=(8,32+b_0)$. \par Join $E_L$ to the last $x$ input edge and auxiliary vertex 8 for the final simplex. Its other two auxiliary edges are unassigned, so its boundary sum is $\pm x_L$.

\hd{5. Exact order.} Each local triangle joined to $E_i$ has boundary sum zero. Deleting a base vertex leaves three auxiliary vertices and hence label zero, while the other deletions give the edge equation multiplied by $\sigma_i$. In layer zero the extra triangle $pah$ also has sum zero since $pa=0$ and $ph=pq=ah$. The two triangles $pqh,pah$ therefore identify the initial generators. Write $g$ for their common class. In layer zero the edge equations express each generator as its label times $g$. At each step the links determine the next two inputs with unit coefficients, and the edge equations propagate the same formula throughout that layer. The final relation gives $x_Lg=0$. \par Conversely, labels modulo $|x_L|$ respect \emph{every} added relation and send $g$ to $1$. In particular, the extra zero-sum relations cannot reduce the order. Hence $H_{k-1}\cong\Z/x_L\Z$.

\hd{6. Separation.} The following argument works for any fixed pattern of signs and input or output choices. We have $4y_t\le y_{t+1}\le11y_t$, $x_{t+1}\ge16x_t$ and $x_t\ge y_t>0$. Indeed, inductively the older terms have magnitudes in total at most $8y_t/3$ and $33x_t/15$, respectively, by geometric summation. Thus $8-8/3>4$, $8+8/3<11$ and $32-33/15>16$, closing the induction from $x_0=y_0=1$.

Compare two words. The $y$ sequence is common. Set $D_t=|x_t-x'_t|$, $P_t=\sum_{j<t}D_j$ and $U_t=\sum_{j<t}|b_j-b'_j|y_j$. Immediately after the first mismatch at $s$, $D_{s+1}=U_{s+1}=y_s>0$. Since $P_{s+1}=0$, this starts the following induction. From then on $15P_t\le D_t$, $U_t\le D_t$ and $y_t\le11D_t$. Indeed $U_{t+1}\le U_t+y_t\le12D_t$. Subtracting the recurrences, each old term costs at most $32D_j+|b_j-b'_j|y_j$ in absolute value. Hence
\[
 D_{t+1}\ge32D_t-32P_t-U_{t+1}\ge16D_t,
\]
which preserves all three bounds since $P_{t+1}=P_t+D_t$ and $y_{t+1}\le11y_t$. Thus the $2^L$ positive orders are distinct. Homotopy invariance gives the claim. Stirling's formula yields $\log_2\log_2 h(n)=n-\tfrac12\log_2 n+O(1)$. \hfill$\square$

\medskip\small\hrule\smallskip
\textbf{Formal verification.} The companion R1c uses Lean 4.37.1. See \texttt{N.Frame.cyclic} in \texttt{Cyclic.lean} and \texttt{N.strong}, \texttt{N.neon} in \texttt{Build.lean}. Run \texttt{bash replay.sh}. The proof reuses the general presentation in [1, Sect.~2] and does not invoke its realization theorem.
\par\noindent [1] T. Coshida, \emph{The logarithmic order of the number of homotopy types of simplicial complexes}, \href{https://hexagonmath.org/2612.07427v3}{Hexagon 2612.07427v3} (2026).
\par\noindent [2] D. Kleitman, \emph{On Dedekind's problem: The number of monotone Boolean functions}, Proc. Amer. Math. Soc. \textbf{21} (1969), 677--682.
\end{document}